\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Recovery and single-pulse ambiguity in time-dependent radial Maxwell scattering},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Recovery and single-pulse ambiguity in time-dependent radial Maxwell scattering}
\ifdefined\AnonymousReview
  \author{Anonymous}
  \hypersetup{pdfauthor={}}
\else
  \author{Lin Tao\\[2pt]\small Independent Researcher, Shanghai, China\\
    \small\href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\enspace
    \href{https://orcid.org/0009-0004-1291-515X}{ORCID: 0009-0004-1291-515X}}
  \hypersetup{pdfauthor={Lin Tao}}
\fi
\date{}

\allowdisplaybreaks[2]
\begin{document}
\maketitle
\begin{abstract}
We study complete free scattering for time-dependent, spherically
symmetric isotropic Maxwell media in which permittivity and permeability
vary independently and equal one outside a compact spacetime cylinder. Freely varied source-free inputs in one real angular
component of each of the electric and magnetic dipoles suffice to
separate wave speed and impedance. In two null coordinates fixed by
exterior laboratory clocks, the two dipoles have reciprocal Liouville
factors. We determine both transformed coefficients directly from
incoming and outgoing states, then use their difference and sum to
recover the impedance and optical geometry separately. The geometry is
converted back to the fixed laboratory radius and time. Equality on all pre-return triangles forces the unknown center-return functions to coincide, giving global exact uniqueness without continuing the scalar inversion through the center. With known speed, varying the profile in either channel alone determines impedance. Yet even at known unit speed, a fixed, smooth finite-energy magnetic-dipole input can be exactly transparent to two distinct, arbitrarily small spacetime-compact impedance modulations. These media give identical complete exterior fields but different values of a fixed local impedance average. This counterexample uses overlap with the pulse's own regular return, and does not preclude specially designed single-input uniqueness.
\end{abstract}

The scalar-impedance formulation separates travel geometry from
electromagnetic impedance for static inverse problems. Time-dependent
modulation requires distinguishing the data and coordinate problems
afresh: the input here is a freely propagated Maxwell state, not a
prescribed timelike boundary value; the output is the complete outgoing
free state, not a frequency-domain reflection coefficient. We keep the
magnetic and electric dipole labels separate and prove that the measured
responses determine their effective scalar coefficients before
identifying either laboratory chart.

The geometry in Sections 3 and 6 also occurs in the author's
\emph{Inverse scattering for time-dependent radial Maxwell pulses}
(unpublished manuscript), which treats matched media and proves local
stability. Here we allow independent impedance, derive an operator
inversion for each channel, and compare a family of inputs with one pulse.
All arguments needed here are given below. The static boundary problem
[2], spatial coefficient optimization [4], and single-source scalar result
[5] involve different data. In particular, the choice of source matters.

\section{Data and precise region}\label{data-and-precise-region}

Use vacuum units and fix the laboratory clock, origin and Euclidean
radius. For each candidate let

\[
D=\varepsilon E,\qquad B=\mu H,\qquad
c=(\varepsilon\mu)^{-1/2},\qquad Z=(\mu/\varepsilon)^{1/2}.
\]

The two scalar coefficients are positive smooth radial functions of
spacetime, equal to one off a common finite cylinder
\([t_-,t_+]\times\{|x|\le R_0\}\). They can vary independently and equal one outside a compact spacetime cylinder. This is
an instantaneous constitutive model. Its physical fabrication is outside
the claim.

Use real source-free vacuum solutions as the common input and output
space, with norm squared \(\int_{\mathbb R^3}(|E|^2+|B|^2)\,dx\) at any
free time. Scattering sends the free solution agreeing with the physical
field in the past to the free solution agreeing with it in the future.
Thus equality of complete outputs includes the full signed free Cauchy
state. The proof uses smooth, compactly supported Cauchy data in a
single fixed real angular component of each dipole. No energy
conservation during the modulation is presumed.

Take any common exterior sphere \(R>R_0\). At an interior event let
\(u\) be the time the inward radial characteristic left \(R\), and \(v\)
the time the outward one reaches \(R\). For medium \(j\), let
\(\tau_j(a)\) be the time of arrival back at \(R\) of the radial path
that leaves at \(a\), reaches zero and immediately travels outward. This
defines a geometric endpoint without imposing any scalar condition at
the center.

\textbf{Claim.} Suppose \(S_{1,m}=S_{2,m}\) and \(S_{1,e}=S_{2,e}\). For
every \(a<b\) with

\[
b<\min\{\tau_1(a),\tau_2(a)\},\qquad
\Delta_{a,b}=\{(u,v):a\le u\le v\le b\},
\tag{1}
\]

the inverse coordinate maps \(\Phi_j=(T_j,\rho_j)\) from
\(\Delta_{a,b}\) to laboratory time and radius agree. On their common
image,

\[
c_1(t,r)=c_2(t,r),\qquad Z_1(t,r)=Z_2(t,r).
\tag{2}
\]

Equivalently the comparison covers \(u\le v<\min_j\tau_j(u)\) by taking
the union of these triangles. Each closed triangle in (1) stays a
positive distance from both centers. No value of either return function
is an input. Section 5 gives an exact criterion for the cutoff using the
data alone.

\section{The two physical scalars}\label{the-two-physical-scalars}

The source-free equations are

\[
B_t=-\nabla\times E,\qquad D_t=\nabla\times H,\qquad
\nabla\cdot B=\nabla\cdot D=0.
\tag{3}
\]

The curl equations propagate both constraints. In \((E,H)\) the time
matrix is \(\operatorname{diag}(\varepsilon I,\mu I)\), the curl blocks
have opposite signs, and the terms with \(\varepsilon_t,\mu_t\) are of
order zero. This is a smooth symmetric hyperbolic Cauchy system. For
example, its principal symbol on \((s,\xi)\) has quadratic form

\[
s(\varepsilon |E|^2+\mu |H|^2)+2\,\xi\cdot(E\times H),
\]

positive for \(s>c|\xi|\). One can use a constant cone speed larger than
\(\sup c\) in the Cauchy results of {[}1{]}. Smooth compact data give
smooth solutions with uniformly bounded spatial support on bounded time
intervals. The sharper local energy identity used below follows by
dotting (3) with \(H,E\),

\[
\mathcal E=\tfrac12(\varepsilon |E|^2+\mu |H|^2),\qquad
\partial_t\mathcal E+\nabla\cdot(E\times H)
=-\tfrac12(\varepsilon_t |E|^2+\mu_t |H|^2),\qquad
|E\times H|\le c\mathcal E .
\tag{4}
\]

Fix a real spherical harmonic \(Y\) of degree one normalized in
\(L^2(S^2)\). Write \(L=2\), \(n=\hat r\), \(P=\nabla_{S^2}Y\) and
\(X=n\times P\). The curl identities, with radial coefficients, are

\[
\begin{aligned}
\mathcal C U:=\nabla\times((U/r)X)
   &=-\frac{LU}{r^2}Yn-\frac{U_r}{r}P,\\
\nabla\times(A Yn+C P)&=\frac{(rC)_r-A}{r}X .
\end{aligned}
\tag{5}
\]

They follow from \(\Delta_{S^2}Y=-LY\) and the spherical curl formula.
In the channel conventions below, a subscript \(r\) on a vector denotes
its radial component and on a scalar denotes differentiation.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Dipole
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Fields represented by \(U\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\((p,k)\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Magnetic \(m\) (TE, \(E_r=0\)) & \(B=\mathcal C U\), \(E=-(U_t/r)X\) &
\((\varepsilon,\mu^{-1})\) \\
Electric \(e\) (TM, \(H_r=0\)) & \(D=\mathcal C U\), \(H=(U_t/r)X\) &
\((\mu,\varepsilon^{-1})\) \\
\end{longtable}

For \(m\), Faraday's law holds identically. The \(X\) coefficient of
\(\nabla\times H\) is \([-(\mu^{-1}U_r)_r+L\mu^{-1}U/r^2]/r\), while
that of \(D_t\) is \(-(\varepsilon U_t)_t/r\). For \(e\), Ampère's law
holds identically and the \(X\) coefficient of \(\nabla\times E\) equals
that of \(-B_t\). This gives, in either row,

\[
\partial_t(p U_t)-\partial_r(k U_r)+\frac{L k}{r^2}U=0.
\tag{6}
\]

In particular the time derivative acts on the constitutive factor too.
Explicitly, apply the magnetic row in the swapped medium
\((\mu,\varepsilon)\) and write its fields with primes. The substitution
\((E,H,D,B)=(H',-E',B',-D')\) gives the electric row in the original
medium. This identity between equations requires no relation between the
two measured responses.

These formulas also follow by projection of a full smooth Maxwell
solution on \(r>0\). For \(m\) the \(Y\) coefficient of \(B_r\) gives
\(U=-r^2\langle B_r,Y\rangle_{S^2}/L\). The divergence constraint then
gives the \(P\) coefficient of \(B\) in (5), and radial Faraday gives
the \(X\) coefficient of \(E\) in the table. For \(e\) use \(D_r\) and
radial Ampère. Radial multiplication and (5) close these components. In
particular \(U\) is observable from the fields without a potential gauge
or a time integration constant. The center is governed throughout by the
full smooth Maxwell evolution. In vacuum either row has norm squared

\[
L\int_0^\infty\left(|U_t|^2+|U_r|^2+L|U|^2/r^2\right)\,dr
\tag{7}
\]

for a pure mode, by orthogonality and \(\|P\|_2^2=\|X\|_2^2=L\).

\section{Common labels and reciprocal Liouville
factors}\label{common-labels-and-reciprocal-liouville-factors}

Work in one medium and suppress its index. Define the times
\(A(u,r),B_*(v,r)\) of the two rays at radius \(r\) by

\[
A_r=-1/c(A,r),\qquad (B_*)_r=1/c(B_*,r),\qquad
A(u,R)=u,\quad B_*(v,R)=v .
\tag{8}
\]

The label derivatives \(A_u,(B_*)_v\) are strictly positive. Each solves
a scalar homogeneous linear variational ODE with initial value one.
Positivity and boundedness of \(c\) and \(1/c\) ensure the times at
\(r=0\) are defined for all labels, and each of the two time maps there
is onto. Thus \(B_*(\tau(u),0)=A(u,0)\) defines a smooth strictly
increasing \(\tau\) with \(\tau(u)>u\).

For \(u\le v<\tau(u)\), \(A(u,r)-B_*(v,r)\) is strictly decreasing in
\(r\), positive at zero and nonpositive at \(R\). Its unique zero is
\(\rho(u,v)\) and the common time is \(T(u,v)\). The derivative in \(r\)
at the zero is \(-2/c\). Implicit differentiation gives, at the
intersection,

\[
T_u=A_u/2>0,\quad T_v=(B_*)_v/2>0,\qquad
\rho_u=cT_u>0,\quad \rho_v=-cT_v<0 .
\tag{9}
\]

In particular the Jacobian determinant is \(-2cT_uT_v\). Each event has
unique ray labels by the ODEs. These formulas extend from positive
radius to the first meeting at zero, where \(T_u,T_v\) remain finite and
strictly positive. On the diagonal \((T,\rho)=(u,R)\). In the exterior
half \(u\ge v\) set

\[
u=t+r-R,\qquad v=t-r+R,\qquad
T=(u+v)/2,\qquad \rho=R+(u-v)/2 .
\tag{10}
\]

The vacuum collar makes the charts join smoothly. For (1) the whole
square \(Q=[a,b]^2\) is now available. Its half \(u\ge v\) is in the
known exterior. Each candidate uses its own chart inside, and the same
chart for both of its dipoles.

Write \(\widetilde U=U\circ\Phi\) and evaluate material factors at
\(\Phi=(T,\rho)\) in the rest of this section. Since \(k=pc^2\), put
\(w=pc\). With \(J=\partial(T,\rho)/\partial(u,v)\), the divergence
transformation in (6) uses

\[
|\det J|J^{-1}
\begin{pmatrix}p&0\\0&-k\end{pmatrix}J^{-{\mathsf T}}
=\begin{pmatrix}0&w\\w&0\end{pmatrix},\qquad
|\det J|\frac{Lk}{\rho^2}=2wG,\qquad
G=\frac{Lc^2T_uT_v}{\rho^2}=-L\frac{\rho_u\rho_v}{\rho^2}.
\tag{11}
\]

This follows by (9), or by changing variables in the weak form. Thus

\[
\partial_u(w\widetilde U_v)+\partial_v(w\widetilde U_u)
       +2wG\widetilde U=0.
\]

Set \(h=\sqrt w\) and \(\psi=h\widetilde U\). The derivative sum equals
\(2h\psi_{uv}-2h_{uv}\psi\), so

\[
\psi_{uv}+q\psi=0,\qquad q=G-h_{uv}/h .
\tag{12}
\]

With \(\lambda=\tfrac12\log(Z\circ\Phi)\) the two rows of (6) give

\[
\begin{aligned}
w_m&=\varepsilon c=Z^{-1}, & h_m&=e^{-\lambda},&
q_m&=G+\lambda_{uv}-\lambda_u\lambda_v,\\
w_e&=\mu c=Z,              & h_e&=e^{\lambda},&
q_e&=G-\lambda_{uv}-\lambda_u\lambda_v .
\end{aligned}
\tag{13}
\]

Both factors are one in the exterior, where \(q_m=q_e=L/(4\rho^2)\).
This vacuum value checks the factor of four for the unscaled labels in
(10).

\section{How scattering supplies the three sides of the
square}\label{how-scattering-supplies-the-three-sides-of-the-square}

Fix a channel. All the arguments in this section apply to either row of
(6).

\subsection{Exterior histories from complete free
states}\label{exterior-histories-from-complete-free-states}

Use the same smooth compact Cauchy input for the two candidates. The
scalar difference \(W=U_1-U_2\) in \(r\ge R\) vanishes in the free past
and, by the hypothesis on the complete output, in the free future. It
has bounded radial support throughout the intervening compact time
interval by finite propagation. Here equality in energy of smooth free
states implies equality of their fields, and (5) reads off the scalar.

In the exterior, Fourier transformation in laboratory time gives

\[
\left(-\frac{d^2}{dr^2}+\frac{L}{r^2}-\omega^2\right)\widehat W(\omega,r)=0 .
\tag{14}
\]

For each real \(\omega\), both radial Cauchy values vanish at
sufficiently large \(r\). ODE uniqueness down to \(R\) and Fourier
injectivity give \(W=0\) throughout the exterior, including during
modulation. This uses the vacuum equation only there. In particular it
determines the trace on \(u=b\), \(a\le v\le b\), from scattering in the
uniqueness sense.

\textbf{Output convention check.} The same argument works if the free
output is represented by its complete signed outgoing radiation profile.
For the probes here, take a late free slice \(t_0\) and put
\(\sigma=t-t_0-r\). Each Cartesian field component solves the free wave
equation with smooth compact data. Kirchhoff's formula confines the late
field to a fixed compact interval of \(\sigma\) and gives smooth limits
of \(rE,rB\) at fixed \((\sigma,n)\). Indeed, on the support of the data
the integration sphere is the graph
\(n\cdot y=r-\sqrt{(r+\sigma)^2-|y_\perp|^2}\) over \(y_\perp\perp n\).
This graph tends smoothly to \(n\cdot y=-\sigma\) and the rescaled
prefactor \(r/[4\pi(r+\sigma)]\) tends to \(1/(4\pi)\), also allowing
the time derivative in the formula. The leading terms in divergence and
Faraday give \(n\cdot E_\infty=0\), \(B_\infty=n\times E_\infty\) after
integration in \(\sigma\) using compact support. Zero signed tangential
radiation for the difference thus makes its entire free energy tend to
zero by integration over the shell. Free energy conservation yields
equal late states.

There is also a direct readout for exact smooth data. Join the known
free past and future scalars by a smooth time cutoff, taking
\(U_{\mathrm{ref}}=(1-\chi)U_{\mathrm{in}}+\chi U_{\mathrm{out}}\) with
the appropriate constant ends. The exterior residual
\(U-U_{\mathrm{ref}}\) has compact spacetime support there. Its Fourier
equation is (14) with right hand side
\(-\widehat{(\partial_t^2-\partial_r^2+L/r^2)U_{\mathrm{ref}}}\). This
is known and compactly supported in radius. The unique solution
vanishing at large radius gives the residual. No physical reversal of
the medium or independent receiver on the sphere is used.

\subsection{Regular incoming dipoles and the two initial
sides}\label{regular-incoming-dipoles-and-the-two-initial-sides}

Take any real \(F\in C_c^\infty((a,\infty))\). Use the \textbf{whole}
vacuum scalar

\[
U_F(t,r)=\left(\partial_r-\frac1r\right)
       \left[F(t+r-R)-F(t-r-R)\right].
\tag{15}
\]

The operator in front intertwines \(-\partial_r^2\) with
\(-\partial_r^2+2/r^2\) by direct differentiation. Its argument is odd
in \(r\), so \(U_F\) is \(r^2\) times a smooth even function near zero.
For degree one \(rX\) is linear in \(x\), hence \((U_F/r)X\) and the
fields in the table are smooth across the origin. They obey both
constraints and have compact spatial support at each time and finite
energy by (7). At sufficiently early times only the inward shell is
present. Both branches in (15) are fixed by one free input.

For \(t\le a\) the free field vanishes in \(r\le R\), and consequently
it already solves the material equations everywhere up to \(a\). At
\(t=a\) the actual field is zero on the closed ball. For later times let
\(s(t)\) be the inward ray starting at \(R\) at \(a\), with
\(s'=-c(t,s)\). Integrate (4) on \(r\le s(t)\). The moving boundary
contributes

\[
\int_{r=s(t)}\left[-(E\times H)\cdot n-c\mathcal E\right]\,dS\le0.
\]

The volume term is bounded above by a constant times the energy in the
ball. Gronwall and smoothness give zero field up to and on this ray
while \(s>0\). This proves \(\psi(a,v)=0\) along the entire left side of
\(Q\).

On \(v=a\) the actual solution equals the free one. Indeed their
difference at \(t=a\) is zero everywhere and the region \(r\ge R+(t-a)\)
stays in vacuum. The exterior energy estimate there has boundary term
\((E_{\mathrm{diff}}\times H_{\mathrm{diff}})\cdot n-\mathcal E_{\mathrm{diff}}\le0\).
In (15) the second argument on this side is \(a-2R\), so by (10)

\[
\psi(u,a)=F'(u)-\frac{F(u)}{d(u)}=:f(u),\qquad
d(u)=R+\frac{u-a}{2}.
\tag{16}
\]

Every \(f\in C_c^\infty((a,b))\) occurs on \([a,b]\). Solve (16) with
\(F(a)=0\) by taking

\[
F(u)=d(u)^2\int_a^u \frac{f(s)}{d(s)^2}\,ds .
\tag{17}
\]

It vanishes near \(a\). Extend using zero-extended \(f\) to the right
and smoothly cut \(F\) off \textbf{after} \(b\). The continuation allows
\(F(b)\ne0\) and avoids a false moment restriction. Later values cannot
change the two initial sides of \(Q\).

We have obtained \(\psi(a,v)=0\), arbitrary test traces
\(\psi(u,a)=f(u)\), and equality of \(\psi(b,v)\) for each such test.
The last side is exterior by (10) and \(h=1\) there. The diagonal
\(r=R\) has never been driven.

\section{One scalar coefficient from the exterior
side}\label{one-scalar-coefficient-from-the-exterior-side}

The following argument works for any continuous real \(q\) on \(Q\),
including one that depends on both labels. It uses the moving field
along a whole row of the square to interpret the measured derivative at
its endpoint.

Let \(\mathcal H=L^2([a,b],\mathbb R)\) and denote
\(g(v)=q(\cdot,v)\in\mathcal H\). For \(z,y\in\mathcal H\) define

\[
(K_z y)(u)=\int_a^u z(s)y(s)\,ds,\qquad
\|K_z\|_{\mathcal H\to\mathcal H}\le\sqrt{b-a}\,\|z\|_2 .
\tag{18}
\]

Integrate (12) in \(u\) using \(\psi_v(a,v)=0\). The solution with
bottom trace \(f\) satisfies

\[
\psi(\cdot,v)=M(v)f,\qquad
M'(v)=-K_{g(v)}M(v),\qquad M(a)=I .
\tag{19}
\]

This bounded-operator ODE follows also by iterating the integral
equation \(\psi(u,v)=f(u)-\int_a^u\int_a^v q(s,y)\psi(s,y)\,dy\,ds\).
For smooth tests the continuous solution agrees with (19) by uniqueness.
The endpoint derivative is the integrated expression

\[
-\partial_v\psi_f(b,v)=\int_a^b q(s,v)\psi_f(s,v)\,ds
=\langle d_b(v),f\rangle_{\mathcal H},\qquad d_b(v)=M(v)^*g(v).
\tag{20}
\]

Thus the data determine \(d_b(v)\) for each \(v\) by density, since (20)
proves boundedness in the auxiliary \(L^2\) norm. In particular there is
no point evaluation of a general \(L^2\) state. The derivative is along
the known exterior side, taken first for the smooth physical probes.
This use of density concerns exact identities only.

To see why (20) determines \(g\) even though \(M\) is unknown, let \(N\)
solve \(N'=NK_g\), \(N(a)=I\), with \(g=g(v)\). These linear ODEs exist
on the entire interval by boundedness and continuity. Then \((NM)'=0\)
and \((MN)'=-K_g(MN)+(MN)K_g\) with initial value \(I\), so both
products are \(I\). Consequently

\[
g(v)=N(v)^*d_b(v),\qquad
N'(v)=N(v)K_{N(v)^*d_b(v)},\qquad N(a)=I .
\tag{21}
\]

This is a closed forward equation driven by the data. For two operators
\(N_1,N_2\) the difference of the right hand sides at the same \(v\) has
norm at most

\[
\sqrt{b-a}\,\|d_b(v)\|_2
      \big(\|N_1\|+\|N_2\|\big)\|N_1-N_2\|
\]

by (18). The data vector is continuous by (19)--(20). Uniqueness follows
by Gronwall on the interval of the two actual solutions. Thus the same
side traces imply the same \(g(v)\) in \(\mathcal H\) for every \(v\),
and continuity gives the same \(q\) pointwise on \(Q\). Equation (21)
computes an inverse on the auxiliary profile space by forward
integration from \(a\). It requires no inverse Maxwell scattering
experiment.

Applying this argument to the two labeled channels gives
\(q_{1,m}=q_{2,m}\) and \(q_{1,e}=q_{2,e}\) in the common labels, even
though the two interior charts have yet to be compared.

\subsection{Finding the extent of the comparison without a supplied
return
time}\label{finding-the-extent-of-the-comparison-without-a-supplied-return-time}

To specify the region from exact data, fix \(a\) and use either channel.
For a trial \(b>a\) ask whether a continuous \(q\) on \([a,b]^2\) can
reproduce \textbf{all} the exterior traces on \(a\le v\le u\le b\) by
the integral equation following (19), with (16) for every
\(F\in C_c^\infty((a,\infty))\). These traces are already determined by
Section 4.1. The criterion uses only existence of a continuous
coefficient and equality of measured functions.

Every \(b<\tau(a)\) passes. If \(b\ge\tau(a)\) passed, restrict this
same integral equation to each \([a,d]^2\) with \(a<d<\tau(a)\). The
exterior measurements there include \(u=d\). By (17)--(21) the putative
coefficient must agree on each smaller square with the physical one. Yet
along \(u=a\) as \(v\uparrow\tau(a)\), \(\rho\downarrow0\) and
\(Lc^2T_uT_v\) has a strictly positive finite limit by (8)--(9). The
term \(h_{uv}/h\) stays bounded by smoothness, positivity and the
nonzero intersection derivative \(-2/c\) up to zero. Hence
\(q(a,v)\to+\infty\), contradicting continuity on the trial square. The
supremum of passing endpoints is precisely \(\tau(a)\). In particular
identical data force identical cutoffs. No reflection law at zero enters
the test.

\section{Nonlinear separation and the laboratory
coordinates}\label{nonlinear-separation-and-the-laboratory-coordinates}

Return to a strict triangle (1). Use the now common pair of functions in
(13).

\subsection{Impedance}\label{impedance}

Define \(D_q=(q_m-q_e)/2\) and \(S_q=(q_m+q_e)/2\). Then

\[
\lambda_{uv}=D_q,\qquad S_q=G-\lambda_u\lambda_v.
\tag{22}
\]

The exterior collar fixes \(\lambda=\lambda_u=\lambda_v=0\) on \(u=v\).
For \(u\le v\) this gives the explicit formulas

\[
\begin{aligned}
\lambda_u(u,v)&=\int_u^v D_q(u,y)\,dy,\\
\lambda_v(u,v)&=-\int_u^v D_q(x,v)\,dx,\\
\lambda(u,v)&=-\int_u^v\int_x^v D_q(x,y)\,dy\,dx .
\end{aligned}
\tag{23}
\]

All integrals stay in the triangle. The normal derivative information
supplied by the collar removes the possible summands of one variable in
a mixed primitive. Thus \(Z\circ\Phi=e^{2\lambda}\) and

\[
G=S_q+\lambda_u\lambda_v
\tag{24}
\]

are separately identified. Averaging alone would leave the quadratic
term in (22).

\subsection{Radius}\label{radius}

For each candidate set \(y_j=\log(\rho_j/R)\). Equation (11) gives

\[
(y_j)_u(y_j)_v=-G/L,\qquad
(y_j)_u>0,\quad (y_j)_v<0,\qquad y_j(s,s)=0 .
\tag{25}
\]

The signs come from the ray orientations in each candidate separately.
Subtract the two product equations with \(\delta=y_1-y_2\) to obtain

\[
(y_1)_v\,\delta_u+(y_2)_u\,\delta_v=0 .
\tag{26}
\]

From any point of the triangle follow the vector
\((-(y_1)_v,-(y_2)_u)\). It increases \(u\) and decreases \(v\), so
before meeting the diagonal it stays in the subtriangle between the
starting labels. On that compact set both component magnitudes have
positive lower bounds by (9) and \(\rho_j>0\). The gap \(v-u\) therefore
reaches zero in finite parameter time. Equation (26) keeps \(\delta\)
constant on the curve, and its diagonal value is zero. This proves
\(\rho_1=\rho_2=:\rho\). Each candidate already supplies a smooth
solution, so uniqueness in this sign class suffices.

\subsection{Laboratory time and speed}\label{laboratory-time-and-speed}

Eliminating \(c\) from (9) now yields the same linear transport equation
for both time functions,

\[
\rho_v (T_j)_u+\rho_u (T_j)_v=0,\qquad T_j(s,s)=s .
\tag{27}
\]

The vector \((-\rho_v,-\rho_u)\) again reaches the diagonal inside the
triangle. If it reaches \((s,s)\), then \(T_j(u,v)=s\). Hence
\(T_1=T_2=:T\). The clock and radius are both fixed, and at the event
\(\Phi(u,v)=(T,\rho)\) one has

\[
\boxed{\displaystyle
c\circ\Phi=\frac{\rho_u}{T_u}=-\frac{\rho_v}{T_v},\qquad
Z\circ\Phi=e^{2\lambda}.}
\tag{28}
\]

The nonvanishing Jacobian and unique ray labels proved in Section 3
convert (28) to (2) on a single laboratory region. The original
parameters there are \(\varepsilon=1/(cZ)\) and \(\mu=Z/c\). Separate
relabelings of the two null families are fixed by their launch and
arrival times at \(R\). Equations (25)--(27) rule out a residual change
of interior radius or clock within the prescribed isotropic laboratory
model.

\section{Equality in the full laboratory cylinder}
The equality on strict triangles entails global exact equality in this
radial class. Fix an incoming label \(u\) and suppose for contradiction
that \(\tau_1(u)<\tau_2(u)\). For all \(u\leq v<\tau_1(u)\), both inverse
maps are defined and their radii agree by the strict-triangle result:
choose a square with \(a=u\) and \(v\leq b<\tau_1(u)\). As
\(v\uparrow\tau_1(u)\), the first radius tends to zero, while the second
has a strictly positive limit because the label pair is still in the
second punctured domain. Hence the return times coincide, independently
of the data-only return test above. This argument does not solve the
scalar inverse equation across the center.

Every laboratory event with \(0<r\leq R\) has some labels
\(u\leq v<\tau(u)\). The strict triangles thus identify both coefficients
at every such event, with the same physical time and radius. The
exterior is vacuum and equality at \(r=0\) follows by Cartesian
smoothness. Writing \(\varepsilon=1/(cZ)\) and \(\mu=Z/c\) recovers the
original pair of constitutive coefficients everywhere.

\textbf{Checks and scope.} In vacuum \(\rho=R+(u-v)/2\) and
\(T=(u+v)/2\) satisfy (25)--(28), giving \(c=Z=1\). Exchanging
\(\varepsilon\) and \(\mu\) reverses \(\lambda\) and exchanges the two
labeled \(q\)'s, as it should. The inversion uses only strict pre-return triangles. It uses neither an
impedance constraint nor a relation between the two candidates' speeds.
It makes no claim about noise, material synthesis or propagation of the
scalar inverse argument through the center.

\subsection{One channel when the speed is known}
\textbf{Corollary.} Fix the speed throughout the cylinder. Equality of
the scattering maps for either one of the two labeled channels, with
arbitrary incoming profiles, implies equality of the impedances.

Indeed the speed fixes the chart and \(G\). Section 5 determines \(q\)
for the selected channel. By (12), the difference \(H=h_1-h_2\)
satisfies \(H_{uv}=(G-q)H\), with zero value and first derivatives
on the diagonal. On any strict triangle, integration as in (23) gives
\[
 H(u,v)=-\int_u^v\int_x^v (G-q)(x,y)H(x,y)\,dy\,dx .
\]
Writing \(K=\sup|G-q|\), iteration bounds the absolute value by
\(\|H\|_\infty K^n(v-u)^{2n}/(2n)!\), since integrating
\((y-x)^k\) over this triangle divides the next power by
\((k+1)(k+2)\). The bound tends to zero. Either positive factor
in (13) determines the impedance, including at the center by continuity.
The next example keeps the speed and the magnetic channel fixed and
removes only the freedom to vary the input.

\section{Exact ambiguity for one fixed magnetic-dipole pulse}
The complete scattering maps above are very different data from the complete
output of one probe. Even in the subclass with known unit wave speed,
the latter need not fix a prescribed local impedance average. The following
construction changes a medium entirely inside the illuminated, readable shell.
Both alternatives return exactly to the vacuum coefficients before and after
the modulation. They reproduce the full free exterior field, not merely a
single projection of its radiation. The example treats one designed input
and weight and the overlap of the incident packet with its own regular
return through the origin; no claim is made for every input or for a separated
first pass. No claim of passive or dispersive material realizability is needed.

\subsection{Fixed input and target}\label{fixed-input-and-target}

Use units with vacuum speed and impedance one. In this section we reset the null labels to unshifted radiation times, reversing the earlier letter convention. Write \(r=|x|\),
\(v=t+r\), \(u=t-r\). Define \(p(y)=e^{-1/y}\) for \(y>0\) and zero
otherwise. For \(0<a<b\) set

\[
C_{a,b}(s)=\frac{p(b^2-s^2)}{p(b^2-s^2)+p(s^2-a^2)}.
\]

This even smooth cutoff is one for \(|s|\le a\) and zero for
\(|s|\ge b\). Fix once and for all

\[
F(s)=s^4 C_{5,6}(s)/16,\qquad
X(\omega)=e_z\times\omega,\qquad
Q=\{|t|<1/4,\ 2<r<4\}.
\]

The incoming tangential electric radiation field
\(\lim_{r\to\infty}rE(v-r,r\omega)\) is \(-F''(v)X(\omega)\). We read
the full outgoing field as a function of \(u\). Equivalently for this
construction one can retain every exterior field at any radius above
four.

Choose a fixed nonnegative weight \[
W(t,r)=c\,p(1-[128(t+1/32)]^2)\,p(1-[16(r-3)]^2),
\qquad \int W\,dt\,dr=1,
\] with \(c\) the normalizing constant. The target is \[
M(Z)=\int W(t,r) Z(t,r)\,dt\,dr.
\] It is a radial spacetime average, equivalently a spatial volume
average with density \(W/(4\pi r^2)\). Its support avoids the symmetry
time itself. Neither the weight nor the pulse depends on the two media.

\subsection{Physical reduction and the incident
solution}\label{physical-reduction-and-the-incident-solution}

Set \(z=\log Z\), \(\mu=e^z\), \(\epsilon=e^{-z}\) and \(k=e^{-z}\).
Choose a real vector potential \(A=(q(t,r)/r)X\) with zero scalar
potential. Then \(E=-A_t\), \(B=\nabla\times A\), \(D=kE\), \(H=kB\). In
spherical components,

\[
E_\phi=-q_t\sin\theta/r,\quad B_r=2q\cos\theta/r^2,\quad
B_\theta=-q_r\sin\theta/r.
\]

This is the magnetic dipole (TE, \(\ell=1\)). Both divergence
constraints and Faraday's law hold identically. The azimuthal component
of Ampère's law gives the only remaining equation

\[
\partial_t(kq_t)-\partial_r(kq_r)+2kq/r^2=0,
\qquad Lq:=q_{tt}-q_{rr}+2q/r^2=z_t q_t-z_r q_r. \tag{A1}
\]

In particular the time derivative acts on the constitutive coefficient
too. No charge, current or independent effective potential is
prescribed.

Take the vacuum solution \[
q_0=F'(v)+F'(u)-[F(v)-F(u)]/r.
\] Indeed
\(L(\partial_r-1/r)=(\partial_r-1/r)(\partial_t^2-\partial_r^2)\) and
the operand is \(F(v)-F(u)\). Near zero \(q_0=(2/3)r^2F'''(t)+O(r^4)\)
with \(q_0/r^2\) smooth and even in \(r\), so \(A=(q_0/r^2)e_z\times x\)
is regular. At every finite time the fields are spatially compact. At
\(t<-6\) only the incoming term survives, and at \(t>6\) only the
outgoing term survives. Thus the initial pulse can equally be specified
by its smooth finite-energy free Cauchy data at \(t=-7\). The two terms
carry a single profile with the relative sign fixed by central
regularity. The outgoing electric radiation field is \(-F''(u)X\).

On \(Q\) both arguments are in the polynomial interval. Substitution
gives \[
q_0=tr^2,\qquad q_{0t}=r^2,\qquad F''(v)=3v^2/4>0.
\] The dipole electric mode is everywhere active there. The angular axis
nodes play no role in any radial shell. Each point lies on an incoming
ray from the nonzero pulse and an outgoing ray to the receiver. For
example at radius ten the two crossing times are \(v-10\) and \(u+10\).
The window lies away from the origin even though the earlier part of the
pulse has crossed it. This overlap is essential to the chosen design.

\subsection{A compact coefficient by exact
transport}\label{a-compact-coefficient-by-exact-transport}

Let \(T=1/8\), \(\chi=C_{1/16,T}\), \(\rho(r)=C_{1/4,1/2}(r-3)\). For a
real parameter \(b\) prescribe the internal field

\[
q_b=q_0+b\,t r^2\chi(t)\rho(r).
\]

On the closed rectangle \(|t|\le T\), \(2\le r\le4\), the time
derivative is \(r^2[1+b(\chi+t\chi')\rho]\). For all sufficiently small
\(|b|\) it exceeds \(r^2/2\) and the velocity \(V_b=-q_{br}/q_{bt}\) has
absolute value below one, since at zero parameter its supremum is at
most \(1/8\). Here subscripts \(br,bt\) mean derivatives of \(q_b\) in
\(r,t\). Define

\[
S_b=Lq_b/q_{bt},\qquad
\partial_t z_b+V_b\partial_r z_b=S_b,\qquad z_b(-T,r)=0. \tag{A2}
\]

These are exact equations for the desired log impedance. For clarity
extend \(V_b\) by multiplying by \(C_{3/4,7/8}(r-3)\) and setting it to
zero outside the rectangle in radius. Extend \(S_b\) by zero in radius,
since it already vanishes outside \([5/2,7/2]\). Solve on the full
radial line for this time slab. For \(R'(s)=V_b(s,R(s))\), \(R(t)=r\),
the solution is

\[
z_b(t,r)=\int_{-T}^{t} S_b(s,R(s))\,ds. \tag{A3}
\]

Three checks make this construction global.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Radial support.} A characteristic moves by at most \(2T=1/4\)
  on the slab. A nonzero integral requires a visit to the source shell.
  Consequently \(|r-3|\le3/4\) throughout the support. The auxiliary
  velocity cutoff is one there, and (A1) holds everywhere else by the
  free equation.
\item
  \textbf{Final time.} On the slab within the radial rectangle \(q_b\) is odd in time, \(q_{bt}\) is
  even, and both extended \(V_b,S_b\) are odd. The reflected function
  \(z_b(-t,r)\) solves the very same transport equation and has the same
  data at zero. Uniqueness forward and backward from zero gives
  \(z_b(-t,r)=z_b(t,r)\). Hence \(z_b(T,r)=0\) identically. All time
  jets vanish at \(-T\) by (A2), flatness of the source there and the
  zero initial function. Reflection gives the same at \(T\). Extension
  by zero is smooth.
\item
  \textbf{Smallness.} The coefficients and finite-time flow depend
  smoothly on \(b\) with a common compact support for the solution.
  Since \(S_0=0\), each fixed \(C^m\) norm of \(z_b\) is \(O_m(|b|)\) by
  differentiating (A3). Thus \(z_b\to0\) in the smooth compact-support
  topology and \(Z_b=e^{z_b}>0\). The support is strictly inside \(Q\).
\end{enumerate}

Equation (A1) now holds globally, including the unchanged neighborhood
of the center. The prescribed fields coincide with the incoming Cauchy
data. For fixed coefficients uniqueness follows also by integrating the
Maxwell energy identity for a difference field. The derivative of its
total energy is \(-\tfrac12\int(\epsilon_t|E|^2+\mu_t|H|^2)\,dx\) and is
bounded in absolute value by a bounded multiple of the energy. Zero
initial difference stays zero. Thus (A3) specifies an ordinary
precomputed medium for the forward problem, with no feedback or hidden
source.

\subsection{Exact moment and complete
echo}\label{exact-moment-and-complete-echo}

For every point of the weight support, tracing back to \(-T\) moves the
radius by at most \(T\), so \(|R-3|\le1/16+1/8<1/4\). The whole relevant
path lies on the plateau of \(\rho\). There \(q_b=r^2 f_b(t)\) with
\(f_b=t(1+b\chi)\). The dipole radial operator annihilates \(r^2\), so
(A3) reduces to

\[
z_b(t,r)=\int_{-T}^t\frac{f_b''(s)}{f_b'(s)}\,ds
=\log f_b'(t)=\log(1+b)
\]

on the weight support, since \(f_b'(-T)=1\) and \(|t|<1/16\) there.
Therefore for every sufficiently small \(a>0\),

\[
M(Z_{+a})-M(Z_{-a})=2a,\qquad
\mathcal R_{+a}(u,\omega)=\mathcal R_{-a}(u,\omega)=-F''(u)X(\omega)
\quad\text{for every }u,\omega .
\]

Here \(\mathcal R\) denotes the outgoing electric radiation field. Both
media are nontrivial. In fact \(q_b=q_0\) and \(z_b=0\) outside the
compact construction region, giving equality of all four exterior fields
at every time. The common total output is nonzero. The scattered
difference from vacuum vanishes identically. Inside the target region
\(E_\phi=-(1+b)r\sin\theta\) and \(D_\phi=-r\sin\theta\), which exhibits
directly how the impedance change coexists with illumination. No
asymptotic truncation or linearized inversion enters the equality.

\section*{Declarations}
Funding: None. Conflicts of interest: None.

Data availability: No observational data were used. The supplementary
Python script checks polynomial and differential identities in (12),
(13) and Section 8. The proofs do not depend on this script.

AI assistance. The author directed the research through conversations with an AI assistant. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author checked and understood some, but not all, parts of the work. OpenAI Codex also assisted with proof checking, drafting the known-speed corollary, manuscript revision and symbolic verification.

\section{References}\label{references}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Christian Bär, \href{https://arxiv.org/pdf/1310.0738}{Green-hyperbolic
  operators on globally hyperbolic spacetimes}, §5, Corollaries 5.4--5.5
  and Theorem 5.6. Used for the smooth symmetric hyperbolic Cauchy
  problem and finite propagation. Equation (4) supplies the specific
  moving-boundary argument.
\item
  Yaroslav Kurylev, Matti Lassas and Erkki Somersalo,
  \href{https://arxiv.org/pdf/math/0504320}{Maxwell's Equations with
  Scalar Impedance: Inverse Problems with Data Given on a Part of the
  Boundary}, introduction, equations (1)--(4), Theorem 2.1 and
  §§2.4--2.5. Their material tensors are time independent and their
  inverse data are boundary admittance measurements. Their distinction
  between travel geometry and scalar impedance motivates the comparison.
  The scattering implication here is derived in Sections 3--6.
\item
  Anders Karlsson, Kevin Kreider and Gerhard Kristensson,
  \href{https://lup.lub.lu.se/record/530204/file/624845.pdf}{Wave
  splitting and imbedding equations for a spherically symmetric
  dispersive medium}, Lund report TEAT-7012 (1991), §§1--2. A direct
  spherical scattering reference for vector harmonic reduction in a
  dispersive model. Equations (5)--(6) above are derived for the
  instantaneous spacetime-dependent coefficients of this paper.

\item Beilina, Cristofol and Niinimäki,
  \href{https://arxiv.org/abs/1512.00675}{Optimization approach for the simultaneous reconstruction of the dielectric permittivity and magnetic permeability functions from limited observations}.
  Their time-domain inverse problem concerns spatial coefficients and different boundary/initial data.
\item Feizmohammadi and Kian,
  \href{https://arxiv.org/abs/2002.11598}{Global recovery of a time-dependent coefficient for the wave equation from a single measurement}.
  Their uniqueness theorem uses a specially constructed single exterior source for a scalar potential, not an arbitrary fixed radial pulse.
\item Li and Horsley, \href{https://doi.org/10.1103/PhysRevResearch.6.043035}{Moving impedance profiles make one-way, spectrum-reshaping mirrors}.
  Their exact fixed-index solutions concern plane geometry and impedance depending on a moving coordinate; the present radial construction is compact in space and time and controls the complete exterior time trace and an interior moment.

\end{enumerate}

\end{document}